\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm,top=27mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Luke},pdftitle={Compactified Jacobians and a question of Shen}]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\E}{\mathcal E}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\ch}{ch}
\newtheorem*{thm}{Theorem}
\title{\vspace{-2em}\Large\bfseries Compactified Jacobians and a question of Shen}
\author{Luke}
\date{}
\begin{document}
\maketitle
\vspace{-1.7em}
\begin{abstract}
For every $g\geq 2$ we give a negative answer to Shen's question on hyperk\"ahler manifolds of Jacobian type. Let $(S,H)$ be a complex polarized K3 surface with $\operatorname{Pic}(S)=\mathbb{Z}H$ and $H^2=2g-2$. The degree $g-1$ compactified relative Jacobian over $|H|$ is of Jacobian type but is birational to no Hilbert scheme of points on a K3 surface. A pencil in $|H|$ gives a surface realizing the Beauville--Bogomolov pairing on the transcendental lattice. We compute the pairing using the Mukai isometry and independently using the formulas of Poincar\'e and Fujiki.
\end{abstract}

\noindent
Let $F$ be a complex projective hyperk\"ahler manifold with Beauville--Bogomolov
form $b$ and $T(F)=\NS(F)^\perp\subset H^2(F,\Z)$. Following Shen
\cite[Def.~1.1]{Sh}, $F$ is \emph{of Jacobian type} if a surface
$f:X\to F$ realizes the pairing
\begin{equation}\label{minimal}
  \int_X f^*\alpha\,f^*\beta=b(\alpha,\beta)
  \qquad(\alpha,\beta\in T(F)).
\end{equation}
Shen asks whether a manifold of $K3^{[g]}$-type with this property must be
birational to the Hilbert scheme of $g$ points on some K3 surface
\cite[arXiv version, p.~4]{Sh}. The answer is negative in every dimension $2g\ge4$.

\begin{thm}
Let $(S,H)$ be a polarized K3 surface with $\Pic(S)=\Z H$ and $H^2=2g-2$,
$g\ge2$. Then $F=M_H(0,H,0)$ is of $K3^{[g]}$-type and of Jacobian type,
yet is birational to no $Y^{[g]}$ for any K3 surface $Y$. A surface
realizing \eqref{minimal} is the blow-up of $S$ at the base points of a general pencil.
\end{thm}

\subsection*{1. The lattice obstruction}
Such surfaces exist in every genus by taking a very general primitive
polarization. The system $|H|\simeq\PP^g$ is base point free
\cite[Thm.~2.4]{D}. Every member is integral since $H$ cannot split into
two nonzero effective classes. A pure one-dimensional sheaf of class $H$
has generic length one on its support. The support ideal therefore kills it
by purity. It is torsion free of rank one on that curve, hence stable since
any proper nonzero subsheaf has quotient of positive finite length.

Thus $\pi:F\to|H|$ is the degree $g-1$ compactified relative Jacobian.
The primitive Mukai vector $v=(0,H,0)$ has square $2g-2$. The K3 moduli
theorem gives projectivity, the claimed deformation type and an integral
Hodge isometry $\mu:v^\perp\to H^2(F,\Z)$ \cite[Thms.~3.1 and 3.8]{MM}.
For the pairing $c\cdot c'-rs'-r's$ on Mukai triples we have
\[
 v^\perp=\bigl(\Z(1,0,0)\oplus\Z(0,0,1)\bigr)\perp(0,T(S),0).
\]
The first summand is the entire algebraic lattice, so $\NS(F)\simeq U$
has determinant $-1$ (also \cite[proof of Thm.~B]{ADM}).
Birational maps preserve the integral Hodge lattice. For a K3 surface $Y$,
$\NS(Y^{[g]})=\NS(Y)\perp\langle-2(g-1)\rangle$
\cite[\S3.2.1 and Prop.~3.13]{D}. Rank and signature would force
$\NS(Y)=\langle2d\rangle$, $d\ge1$, giving absolute determinant
$4d(g-1)\ge4$.

\newpage
\subsection*{2. The fourfold case}
Write $\ell=\pi^*c_1(\OO(1))$ and $\theta=[\Theta]$ for the relative theta
class. In all genera $b(\ell,\ell)=0$ and $b(\ell,\theta)=1$
\cite[Ex.~2.2]{Sa}. For $g=2$ the integral divisor $\Theta$ dominates
$\PP^2$, so a general line cuts out an integral surface on it by Bertini.
Resolve this surface. For $\alpha,\beta\in T(F)$ the polarized Fujiki
relation gives
\[
 \int_F\ell\,\theta\,\alpha\,\beta=b(\ell,\theta)b(\alpha,\beta)=b(\alpha,\beta),
\]
as the two other pairings vanish. This proves the fourfold assertion directly.

In higher dimensions a direct use of the divisor product
$\ell^{g-1}\theta^{g-1}$ gives a multiplier of $(g-1)!$. Dividing the
product by this number gives a rational class, but one still needs
an actual surface for \eqref{minimal}. We construct one by translating
the Abel curves over a pencil to the desired degree.

\subsection*{3. The pencil and its family of sheaves}
Choose a pencil $\Lambda\subset|H|$ generated by two general members.
They intersect transversely in a set $B$ of $2g-2$ points. The incidence
surface and its two projections are
\[
 X=\{(x,t)\in S\times\Lambda:x\in C_t\}\simeq\operatorname{Bl}_B S,
 \qquad \rho:X\to S,\quad h:X\to\Lambda.
\]
Fix $p\in B$. Independence of the two defining differentials at $p$
makes every $C_t$ smooth there. On $S\times X$ with projections $q,r$
to $S,X$, respectively, put
\[
 D=\{(y,z): y\in C_{h(z)}\},\qquad P=\{p\}\times X,\qquad
 \Gamma=\{(\rho(z),z):z\in X\}.
\]
The family $D\to X$ is flat by base change from the pencil. Its section
$P$ lies in the smooth locus and is Cartier on $D$. For the inclusions
$i:D\hookrightarrow S\times X$ and $j:\Gamma\hookrightarrow S\times X$,
set $L=\OO_D(gP)$ and form
\begin{equation}\label{kernel}
 0\longrightarrow\E\longrightarrow i_*L
 \longrightarrow j_*(L|_\Gamma)\longrightarrow0.
\end{equation}
The last two sheaves are flat over $X$, hence so is $\E$, and the sequence
is exact on every fibre. At $(x,t)$ we obtain
$\mathcal I_{x/C_t}\otimes\OO_{C_t}(gp)$, pushed forward to $S$.
It is rank one and torsion free on $C_t$, with Euler characteristic
$(1-g)+g-1=0$, even at singular $x$. This construction requires no
Cartier assumption on $\Gamma$ in $D$.

The flat family of stable sheaves defines a classifying morphism $f:X\to F$
by corepresentability \cite[Thm.~4.3.4]{HL}. On smooth fibres this is
$x\mapsto\OO_{C_t}(gp-x)$, a translated negative Abel embedding
(cf.~\cite[\S3.6]{Sw}). Distinct fibres have distinct supports. Thus $f$ is generically
one-to-one onto its image. The class $f_*[X]$ is the integral class
of this surface. In particular, the pencil supplies a single effective
cycle with multiplicity one.

\newpage
\subsection*{4. Pullback of transcendental classes}
Choose a quasi-universal sheaf $\mathcal U$ of similitude $m$ on $S\times F$.
By \cite[Def.~4.6.1 and Prop.~4.6.2]{HL},
$(1_S\times f)^*\mathcal U\simeq\E\otimes r^*V$ for a rank-$m$ bundle $V$
on $X$. Thus a universal sheaf on the coarse space is unnecessary.

Use the dual-kernel convention of \cite[Def.~3.6 and Lem.~3.7]{MM}.
For $a\in T(S)$, only $\ch_2$ contributes in degree two after integration
over $S$, since the sheaf has rank zero and $c_1(S)=c_1(F)=0$.
Derived duality preserves $\ch_2$. Flatness over $F$ permits ordinary
pullback of the kernel. Hence
\begin{align*}
 f^*\mu(0,a,0)
 &=m^{-1}r_*\bigl(q^*a\,\ch_2(\E\otimes r^*V)\bigr)\\
 &=r_*\bigl(q^*a\,\ch_2(\E)\bigr),
\end{align*}
since the extra term is $(a\cdot H)c_1(V)/m=0$.
The divisor sequence for $D$, the $g$ twists along $P$ and \eqref{kernel} give
\[
 \ch_2(\E)=-\tfrac12[D]^2+g[P]-[\Gamma].
\]
Indeed each twist adds a line bundle on $P$, and the graph quotient has
generic length one. As $[D]=q^*H+r^*h^*c_1(\OO_\Lambda(1))$, the square
term pairs to zero with $a$ after pushforward. The constant section also
contributes zero. The graph gives $f^*\mu(0,a,0)=-\rho^*a$, integrally
since $H^2(X,\Z)$ is torsion free. Thus for $a,a'\in T(S)$,
\[
 \int_X\rho^*a\,\rho^*a'=\int_S aa'=b\bigl(\mu(0,a,0),\mu(0,a',0)\bigr).
\]
By the splitting in \S1 this proves \eqref{minimal} on all of $T(F)$.\hfill$\square$

\subsection*{5. An independent check by Poincar\'e and Fujiki}
The coefficient in \eqref{minimal} can also be computed without a universal
kernel. Let $\sigma$ be a holomorphic symplectic form on $F$ and let
$\omega$ be a smooth closed $(1,1)$-form representing $\theta$.
By successive Bertini, $W=\pi^{-1}(\Lambda)$ is smooth of class $\ell^{g-1}$.
Over the smooth curves, use a local coordinate $t$ on $\Lambda$. Since
the fibres $A_t$ are Lagrangian, $\sigma|_W=dt\wedge\eta$ locally.
The vertical restriction $\eta_t$ is well defined and holomorphic on $A_t$,
hence closed.

For $u_t=f|_{C_t}$, translation and inversion preserve the Abel curve
class in even cohomology. Thus Poincar\'e's formula \cite[p.~25]{ACGH}
for the principal polarization gives
\[
 \int_{C_t}u_t^*(\eta_t\wedge\overline{\eta_t})
 =\int_{A_t}\eta_t\wedge\overline{\eta_t}\wedge
       \frac{\omega_t^{g-1}}{(g-1)!}.
\]
Both base differentials already occur in $\sigma\wedge\bar\sigma$, so only
vertical restrictions enter the fibre integrals. Integrate over the smooth
part of the pencil. The omitted fibres have measure zero on $X$ and $W$,
and the top forms on both spaces are smooth everywhere. Consequently
\[
 \int_X f^*\sigma\wedge f^*\bar\sigma
 =\frac{1}{(g-1)!}\int_F\ell^{g-1}\theta^{g-1}\sigma\bar\sigma
 =b(\sigma,\bar\sigma).
\]
Indeed the Fujiki constant is $(2g)!/(2^g g!)$ \cite[\S3.2.1]{D}.
In the polarized sum $\sigma$ must pair with $\bar\sigma$ and every $\ell$
with a $\theta$, leaving exactly $(g-1)!$ matchings of weight $b(\sigma,\bar\sigma)$.

The difference of the two pairings on $T(F)_\Q$ pairs only complementary
Hodge types. Since $h^{0,2}=1$, its radical contains $H^{2,0}$ after
complexification. The radical is a rational Hodge substructure. Its
$b$-orthogonal complement in $T(F)_\Q$ is therefore of type $(1,1)$,
hence zero by Lefschetz $(1,1)$ and nondegeneracy of $\NS(F)$. This
recovers \eqref{minimal} without any genericity assumption on the period.

\newpage
\subsection*{6. Other degrees}
For each integer $s$, let $F_s=M_H(0,H,s)$. This is the compactified relative
Jacobian of degree $g-1+s$. To construct a surface in $F_s$, use $\OO_D((g+s)P)$ in \S3. The fibre sheaf now has Euler characteristic $s$.
In the calculation of \S4 only the
coefficient of $[P]$ changes in $\ch_2$. Put $N=2g-2$ and $k=\gcd(N,s)$.
An algebraic Mukai vector $(r,mH,t)$ belongs to $(0,H,s)^\perp$
exactly when $mN=rs$. Thus a basis for $\NS(F_s)$ and its Gram matrix are
\[
 (0,0,1),\quad (N/k,(s/k)H,0),\qquad
 \begin{pmatrix}0&-N/k\\-N/k&N(s/k)^2\end{pmatrix}.
\]
In particular $|\det\NS(F_s)|=(N/k)^2$. The orthogonal complement of this lattice in $(0,H,s)^\perp$ is
$(0,T(S),0)$, so \S4 still proves Jacobian type. If $F_s$ were birational to $Y^{[g]}$, we would
have $T(Y)\simeq T(S)$, forcing $|\det\NS(Y)|=N$ since a primitive sublattice of the unimodular K3 lattice and
its orthogonal complement have equal absolute determinant. Thus $|\det\NS(Y^{[g]})|=N^2$, excluding birationality
whenever $k>1$. For $k=1$ these determinants agree, so the comparison
alone gives no obstruction.

\begingroup\raggedright

\endgroup
\end{document}